\documentclass{amsart}
\usepackage{xcolor,amssymb,amsmath,comment}

\newtheorem{Theo}{Theorem}
\newtheorem{Lem}[Theo]{Lemma}
\newtheorem{Prop}[Theo]{Proposition}

\newcommand{\F}{\mathbb{F}_p}
\newcommand{\ord}{\operatorname{ord}_z}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\dep}{\delta}

\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Two-generated Noetherian pro-p groups of infinite rank},
  pdfauthor={Yiftach Barnea, Sean B. Lynch, Jan-Christoph Schlage-Puchta, Matteo Vannacci}
}

\begin{document}

\title{The Fesenko group and the Lubotzky--Mann conjecture}

\begin{abstract}
For every prime $p$, we construct a two-generated Noetherian \mbox{pro-$p$}
group of infinite rank all of whose proper quotients have finite rank.
The construction takes place in the Fesenko group with $q=p$, which
we also prove to be Noetherian.
\end{abstract}

\author[Y. Barnea]{Yiftach Barnea}
\address[Y. Barnea]{Department of Mathematics,\newline
  \hspace*{\parindent}Royal Holloway, University of London, Egham, United Kingdom}

\author[S. B. Lynch]{Sean B. Lynch}
\address[S. B. Lynch]{School of Science\newline
  \hspace*{\parindent}Westlake University, Hangzhou, China}

\author[J. C. Schlage-Puchta]{Jan-Christoph Schlage-Puchta}
\address[J. C. Schlage-Puchta]{Institut f\"ur Mathematik,\newline
  \hspace*{\parindent}Universit\"at Rostock, Rostock, Germany}

\author[M. Vannacci]{Matteo Vannacci}
\address[M. Vannacci]{Dipartimento di Matematica e Informatica ``Ulisse Dini'',\newline
  \hspace*{\parindent}Universit\`a degli Studi di Firenze, Firenze, Italy}

\maketitle

\section{Introduction and results}

All subgroups are closed and generation is topological. A pro-\(p\) group \(P\) is
\emph{Noetherian} if every subgroup is finitely generated. Write \(d(P)\) for the
minimum number of generators and \(\rk P=\sup_{K\le P}d(K)\).

\begin{Theo}\label{main}
Let \(p\) be any prime. In the Nottingham group over \(\F\), with
multiplication given by composition, put
\[
   G=\overline{\langle\,t+t^{p+1},\ t+t^{p(p+1)+1}\,\rangle}.
\]
Then \(G\) is Noetherian of infinite rank, and \(G/N\) has finite rank
for every nontrivial closed normal subgroup \(N\) of \(G\).
\end{Theo}

This gives a negative answer to the question of Lubotzky and Mann
\cite[p.~510]{LM}. Their Proposition~2.5 identifies Noetherianity with
the maximum condition on closed subgroups, and Theorem~2.3 characterises
analyticity by boundedness of \(d\) on open subgroups.
We use the Fesenko group with \(q=p\)
\cite[\S6]{F}, \cite[\S1]{Gr}. We will prove the assertion about quotients
for \emph{every} subgroup of this ambient group. The main point is to control
the possible leading degrees of commutators uniformly over all \(p\)-adic
valuations of the input degree.

The main theorem has been formally verified in Lean~4. The formalised
proof follows the argument presented here, with minor variations,
principally a direct proof of finite generation in place of the Frattini
subgroup argument and a weaker quantitative estimate sufficient to
establish infinite rank.

\section{Depth and composition}\label{sec:depth}
Put \(z=t^p\) and let
\[
 T=\{g_a(t)=t\,a(t^p):a\in 1+z\F[[z]]\}.
\]
Define the depth and the corresponding filtration by
\[
 \dep(g_a)=\ord(a-1),\qquad T_n=\{g\in T:\dep(g)\ge n\},
\]
where \(\dep(1)=\infty\). The composition rule is
\begin{equation}\label{comp}
   (g_a\circ g_b)(t)=t\,b(z)\,a\bigl(zb(z)^p\bigr).
\end{equation}
In particular \(T\) is closed under composition. Its truncations modulo
\(t^{1+pn}\) are finite submonoids of the group of invertible substitutions,
hence groups. The \(n\)-th truncation has order \(p^{n-1}\) and the
truncation map has kernel \(T_n\). Thus \(T\) is pro-\(p\), as their inverse limit.

For \(H\le T\) write \(D(H)=\{\dep(h):1\ne h\in H\}\). The coefficient of
\(z^n\) identifies \(T_n/T_{n+1}\) with \((\F,+)\). Consequently
\begin{equation}\label{depth}
    L\le H,\quad D(L)=D(H) \quad\Longrightarrow\quad L=H.
\end{equation}
Indeed the images of \(L\) and \(H\) modulo \(T_m\) have the same order
\(p^{|D(H)\cap[1,m)|}\) for every \(m\), and \(L\) is closed. Also, left
composition by an element of depth \(m\) adds its leading coefficient to
the coefficient at \(z^m\) in the unit series, leaving earlier coefficients
unchanged. Taking an appropriate power allows any adjustment in \(\F\).

If \(g_a,g_b\in T_n\), then \(a(zb^p)-a(z)\in z^{n+pn}\F[[z]]\).
Modulo \(z^{pn+1}\), composition on \(T_n\) therefore corresponds to ordinary
multiplication of the units. Since \(a(z)^p-1=(a(z)-1)^p\), this proves
\begin{equation}\label{power}
    \dep(g^p)=p\dep(g)\qquad(1\ne g\in T).
\end{equation}
Moreover, modulo \(z^{2n}\) the coefficients in degrees \(n,\ldots,2n-1\)
simply add, so \(T_n/T_{2n}\cong\F^n\).

\section{Depths of commutators}
Fix \(1\ne x=g_a\in H\le T\). Write \(i=\dep(x)\), \(Q=pi\), and use the commutator convention
\[
   [x,y]=(x\circ y)\circ(y\circ x)^{-1}.
\]
For \(m\ge1\) define
\[
     w(m)=m+Qp^{v_p(m)}.
\]
If \(m=p^j v\) with \(p\nmid v\), then \(w(m)=p^j(v+Q)\).
As \(p\mid Q\), we recover \(j=v_p(w(m))\) and then \(m=w(m)-Qp^j\).
In particular, \(w\) is injective.

\begin{Lem}\label{weight}
Let \(y=g_b\) have depth \(n=p^k u\), with \(p\nmid u\) and \(u>Q\).
Writing \(b(z)=1+\sum_{m\ge n}b_mz^m\), we have
\[
     \dep([x,y])=\min_{m\ge n,\,b_m\ne0}w(m).
\]
\end{Lem}
\begin{proof}
Right composition by a series with linear term \(t\) preserves the order
of a difference. Thus the depth in question is the \(z\)-order of
\[
   \frac{(x\circ y)(t)-(y\circ x)(t)}{t}
   = b(z)\bigl(a(zb^p)-a(z)\bigr)
      -a(z)\bigl(b(za^p)-b(z)\bigr).
\]
The first summand has order at least \(i+pn\). In the second,
\[
  b(za^p)-b(z)=\sum_{m\ge n} b_m z^m(a^{pm}-1).
\]
For \(m=p^jv\) as above, the series
\[
  a^{pm}-1=(a^v-1)^{p^{j+1}}
\]
has order \(ip^{j+1}\). The nonzero summands therefore have distinct
orders \(w(m)\). Their minimum is at most \(w(n)=n+Qp^k<2n<i+pn\),
so the term of least degree cannot cancel with any other summand.
\end{proof}

\begin{Lem}\label{shift}
There is an integer \(B>Q\), depending on \(H,x\), with the following property.
If \(p^ku\in D(H)\), \(p\nmid u\) and \(u>B\), then some \(y\in H\) of
depth \(p^ku\) satisfies \(\dep([x,y])=p^k(u+Q)\).
\end{Lem}
\begin{proof}
Put
\[
  S_k=\{u\ge1:p\nmid u,\ p^ku\in D(H)\}.
\]
By \eqref{power},
\(S_k\subseteq S_{k+1}\). Say that \(S_k\) contains a tail of a residue
class modulo \(Q\) if it contains every sufficiently large positive
integer in that class. For each class \(r\) for which this ever happens,
choose the \emph{least} such \(k_r\) and a threshold \(B_r\) for the tail
in \(S_{k_r}\). Choose \(B>Q\) larger than all the \(B_r\). There are only
finitely many classes. Whenever \(S_j\) contains a tail of \(r\), we have
\(k_r\le j\) and \(S_{k_r}\subseteq S_j\). Thus \(S_j\) contains \emph{every}
integer in \(r\) above \(B\). This choice does not presume that any class
has a tail.

We induct on \(k\), simultaneously for all \(u>B\) in \(S_k\).
Choose \(y=g_b\in H\) of depth \(n=p^ku\). In increasing order of \(m\),
use the coefficient adjustment from Section~\ref{sec:depth} to arrange
\[
   b_m=0\qquad(n<m\le w(n),\ m\in D(H)).
\]
All adjustments are in \(H\) and preserve the depth \(n\).

If the minimum in Lemma~\ref{weight} is attained at \(m>n\), then
\(w(m)<w(n)\). Writing \(m=p^jv\) with \(p\nmid v\), we obtain
\(j<k\) and \(v>u>B\). This is already impossible for \(k=0\).
Now \(p^j(v+Q)=\dep([x,y])\in D(H)\), so \(v+Q\in S_j\).
Repeated applications of the induction hypothesis at level \(j\) give
\(v+\ell Q\in S_j\) for all \(\ell\ge1\). The choice of \(B\) gives
\(v\in S_j\). Thus \(m\in D(H)\) and \(n<m<w(n)\), contrary to \(b_m\ne0\).
The minimum is therefore \(w(n)\).
\end{proof}

\section{Proper quotients and finite generation}
\begin{Prop}\label{quotients}
For \(H\le T\) and \(1\ne N\trianglelefteq H\), the group \(H/N\)
has finite rank.
\end{Prop}
\begin{proof}
Choose \(1\ne x\in N\) and take \(Q,B,S_k\) as in Lemma~\ref{shift}
for \(H,x\). We first show~that
\begin{equation}\label{cover}
  u\in S_k,\quad u>B+Q \quad\Longrightarrow\quad p^ku\in D(N).
\end{equation}
Indeed, Lemma~\ref{shift} gives \(u+\ell Q\in S_k\) for all \(\ell\ge0\).
Thus \(S_k\) contains a tail of this residue class. Since \(u-Q>B\),
the choice of \(B\) gives \(u-Q\in S_k\). Apply the lemma to \(u-Q\).
The resulting commutator has depth \(p^ku\) and belongs to \(N\) by
normality.

Now let \(N\le K\le H\). For each \(1\le u\le B+Q\) prime to \(p\)
for which \(p^ku\in D(K)\) for some \(k\), choose \(h_u\in K\) of depth
\(p^{k_u}u\) with \(k_u\) least possible. By \eqref{power} the elements
\(h_u^{p^\ell}\), \(\ell\ge0\), realise all depths \(p^ku\) with \(k\ge k_u\).
Every remaining depth of \(K\) lies in \(D(N)\) by \eqref{cover}.
Consequently the subgroup generated by \(N\) and the chosen \(h_u\)
has the same depths as \(K\), and hence equals \(K\) by \eqref{depth}.
In particular \(d(K/N)\le B+Q\), independently of \(K\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For every nontrivial \(H\le T\), equation \eqref{power} implies that the Frattini subgroup
\[
  \Phi(H)=\overline{H^p[H,H]}
\]
is nontrivial. By
Proposition~\ref{quotients}, \(H/\Phi(H)\) is an elementary abelian
pro-\(p\) group of finite rank, hence finite. Lifts of a basis generate
\(H\). Indeed, any proper closed subgroup is contained in an open subgroup
of index \(p\), as is seen in a suitable finite quotient, and every such
open subgroup contains \(\Phi(H)\). This proves that \(T\), and therefore
\(G\), is Noetherian. Proposition~\ref{quotients} also applies directly to \(G\).

\pagebreak[3]
It remains to show that the numbers of generators of open subgroups of
\(G\) are unbounded. Denote the two generators in Theorem~\ref{main} by
\(x_0,y_0\) in the order given. Their depths are \(1,p+1\), respectively.
Define \(y_{j+1}=[x_0,y_j]\). For \(n>p\) prime to \(p\), the minimum
in Lemma~\ref{weight} with \(Q=p\) is \(n+p\), since \(w(m)\ge m+p\).
Induction~gives
\[
     \dep(y_j)=p+1+jp\qquad(j\ge0).
\]
Put \(G_n=G\cap T_n\). For \(n\ge p+1\), at least \(\lfloor n/p\rfloor\)
of these depths lie in \([n,2n)\). The corresponding elements have
distinct leading positions in \(T_n/T_{2n}\cong\F^n\), so their images
are linearly independent. Hence
\[
    d(G_n)\ \ge\ \dim_{\F}(G_n/G_{2n})\ \ge\ \lfloor n/p\rfloor.
\]
This proves that \(G\) has infinite rank.
\end{proof}

\end{document}